%% file: main.tex
\documentclass[manuscript,screen,review,nonacm]{acmart}
\usepackage{amsmath}
\usepackage{algorithm,algpseudocode}
\setcopyright{none}
\renewcommand\footnotetextcopyrightpermission[1]{}
\graphicspath{{figures/}}
\newcommand{\fig}[4]{\begin{figure}[htbp]\centering\includegraphics[width=.96\linewidth]{#1.pdf}\caption{#2}\Description{#3}\label{#4}\end{figure}}
\begin{document}
\raggedbottom
\title[Certifying Markov Uniqueness by Lattice Reduction]{Algorithm XXXX: Certifying Uniqueness of the First 2.627 Decillion Markov Numbers by Lattice Reduction}
\author{Elleard Felix Webster Heffern}
\orcid{0009-0000-8831-0289}
\affiliation{\institution{Independent researcher}\city{St. Louis}\state{Missouri}\country{USA}}
\email{soldier@alum.mit.edu}
\begin{abstract}
A Markov number is the largest entry in a positive integer solution of $a^2+b^2+M^2=3abM$. Is there only one sorted triple with a given largest entry? We give a reproducible computer-assisted proof of uniqueness for the first $2.627\times10^{33}$ Markov numbers in increasing numerical order. The algorithm groups reduced fractions into 1,273 intervals. Two sites with equal values would give a short integer vector in a lattice with at most four generators. Explicit bounds on the approximation error and exact integer calculations exclude every such vector of nonzero displacement for every pair of intervals, through denominator $125{,}284{,}038{,}727{,}999{,}721$. A global height bound forces every occurrence below a chosen height to lie inside this denominator range. Counting coprime points in four triangles gives the numerical rank guarantee. An independently implemented certificate checker verifies the change of basis and the projection bounds on all 810,901 pairs. The software includes both meshes, independent checks on their inputs, the rank calculation, and a second application to the spacing of integer powers. The unrestricted conjecture remains open.
\end{abstract}
\maketitle
\hypersetup{pdfauthor={Elleard Felix Webster Heffern},pdfsubject={Version 9. Computer-assisted proof and reproducible software for Markov uniqueness},pdfkeywords={Markov numbers, exact computation, lattice basis reduction, Farey fractions, numerical verification}}
\noindent\textit{Version 9, 10 December 2026.}
\input{body}

\par\addvspace{2\baselineskip}
{\centering\textit{for Tian, Mom, and Dad}\par}
\end{document}

%% file: body.tex
\section{What the program certifies}
The Markov numbers begin $1,2,5,13,29,34,89,169,194$. They are the largest entries $M$ in sorted positive integer triples satisfying
\begin{equation}
    a^2+b^2+M^2=3abM,\qquad 1\leq a\leq b\leq M. \label{eq:markov}
\end{equation}
For example, 194 arises from $(5,13,194)$. The uniqueness conjecture asks whether knowing $M$ always determines $a$ and $b$. We count the distinct numbers in increasing order, beginning with 1. A number is certified unique only when \emph{every} sorted triple with that maximum is accounted for.

\textbf{Finite uniqueness theorem.} Each of the first
\begin{equation}
  2{,}627{,}227{,}804{,}668{,}898{,}269{,}244{,}985{,}809{,}909{,}212
  \label{eq:rank}
\end{equation}
Markov numbers is the maximum of exactly one sorted triple. This is a lower bound on the length of an initial segment. The computation also certifies that any two reduced addresses $p/q$ in $[0,1]$ with denominators at most $125{,}284{,}038{,}727{,}999{,}721$ have different values. Section~\ref{sec:rank} proves why the second assertion implies the first.

The program covers intervals of fractions in groups. Two neighboring fractions enclose a \emph{cell}. Inside a cell the logarithm of a matrix eigenvalue is close to an explicitly known linear expression. If two different sites had the same Markov number, their two linear expressions would have to agree to high accuracy. Rounding the expressions to integers turns that near-agreement into a short vector in a lattice, a set of all integer combinations of a few fixed vectors. The program checks how far such a vector moves the fraction coordinates. A vector that moves them cannot be short enough to arise from equal values. It makes 810,901 such tests. The final count uses four triangles under a common height cutoff. A single test covers all pairs of sites in two specified cells within the allowed denominator range.

\textbf{Prior computation.} Rosen and Patterson traversed the triple tree through 30 digits \cite{rosen}. Borosh used modular arithmetic to extend the computation to $10^{105}$ \cite{borosh}. Baragar reported direct verification below $10^{140}$ \cite[Sec.~4]{baragar}. Zagier introduced the same logarithmic height used here. He bounded its error under addition, described the positive integer combinations in a subtree, and counted primitive lattice points in triangles to obtain an asymptotic formula \cite[Lemmas~2--3 and Eq.~(20)]{zagier}. A count of triples, by itself, permits two triples to share their largest entry. Tan and Zhang reported 239,536,376,556 distinct maxima through $10^{500000}$ using fixed-point bounds, a 48-bit screen and modular replay \cite{tan}. The author's magnitude-band verifier compared 1,101,388,071,945 configurations and certified the first trillion numerical ranks \cite{trillion}. These searches evaluate or screen individual candidates. Gaster studied the ordering of these values by using lengths on a surface \cite{gaster}. Our input is a function on integer points. The earlier counts and ordering results help describe that function, but do not certify separation through the denominator reported here. The use of lattice reduction to bound integer combinations of logarithms has a long history, including de Weger's algorithms for exponential Diophantine equations \cite{weger}. Here the extra steps are a uniform error bound over a cell, a displacement test that discards harmless short vectors, and a global proof that the resulting denominator bound protects initial numerical ranks. Our unit of work is an unordered pair of cells. The differences in work units and outputs prevent a timing ratio between the published searches and this program. Section~\ref{sec:runs} gives directly reproducible workloads for both a simple enumeration and the cell algorithm.

\section{Fractions, triples and matrices}
\label{sec:index}
Figure~\ref{fig:cells} gives the start of the construction. Place 1 at $0/1$ and 2 at $1/1$. The fraction formed by adding the two numerators and the two denominators is their \emph{mediant}, written $\oplus$. Thus $\frac01\oplus\frac11=\frac12$ carries 5. For endpoint values $u,v$ and the known value $o$ across the edge, the new value is $h=3uv-o$. Initially $o=1$. For the next two cells the opposite values are $v$ and $u$, respectively. For example, between $0/1$ and $1/2$ we get $3\cdot1\cdot5-2=13$. Between $1/2$ and $1/1$ we get $3\cdot5\cdot2-1=29$.

\fig{v6_Farey_Cells}{Building four cells with cutoff $H_0=29$. Green sites enter the mesh. At each white site the new value exceeds 29 and its cell is kept. The strip puts the four resulting cells in fraction order.}{A tree growing upward from one half, with mediant values 5, 13 and 29 and four stopping values above them. A strip below shows the four adjacent intervals.}{fig:cells}

\textbf{Coverage.} Replacing $M$ in \eqref{eq:markov} by the other quadratic root gives $3ab-M=(a^2+b^2)/M>0$. The polynomial $t^2-3abt+a^2+b^2$ is negative at $t=b$ except when $a=b=1$, since its value there is $a^2-(3a-2)b^2$. Hence the other root is less than $b$ in every remaining sorted triple. Repeated replacement of the largest entry gives a unique path of smaller maxima. For $a=b=1$ the roots are 1 and 2. The greatest common divisor of the three entries is unchanged by a replacement, so it is 1 everywhere. If $a=b$, the equation gives $a^2\mid M^2$, hence $a\mid M$ and $a=1$. The interior tree therefore starts with $(1,2,5)$ and has two distinct upward moves at each triple, obtained by replacing either smaller entry. Indeed $3bM-a>M$ and $3aM-b>M$ for $a,b\geq1$ and $b\leq M$. The two children share the old maximum and retain different smaller entries. Descent sends each child back to its parent. The descent gives a unique predecessor for each triple, even if two different triples could have equal maxima.

Use column vectors $U=(p_U,q_U)$ and $V=(p_V,q_V)$ for the two fractions. Consecutive endpoints satisfy $p_Vq_U-p_Uq_V=1$, first at the boundary and then on both new edges after each split. The inverse of the two-column matrix therefore has integer entries. Every integer vector in the cell has unique nonnegative integer weights $a,b$ with $P=aU+bV$; here the weights count endpoint vectors. An integer vector is primitive when the greatest common divisor of its coordinates is one. Its fraction is then in lowest terms. Every reduced fraction occurs in the mediant construction. Indeed in a cell containing an interior primitive vector, descending to the child containing it subtracts the smaller weight from the larger. Equal positive weights must both be 1, giving exactly the mediant. This process terminates. The two children of each interior fraction correspond to the two upward moves just described. Starting with the boundary triples $(1,1,1)$ and $(1,1,2)$ and the interior triple $(1,2,5)$, this identifies the fraction sites with all sorted triples. Write $M_{\tfrac pq}$ for the largest value at the resulting ordinary address.

\textbf{Matrix evaluation.} Start with these two matrices and replace an ordered pair $X,Y$ by $X,XY$ or by $XY,Y$ after a split:
\begin{equation}
 E=\begin{pmatrix}2&1\\1&1\end{pmatrix},\qquad
 G=\begin{pmatrix}3&4\\2&3\end{pmatrix},\qquad
 \operatorname{tr}(E)=3,\quad \operatorname{tr}(G)=6,\quad \operatorname{tr}(EG)=15 .
 \label{eq:seed}
\end{equation}
Here $\operatorname{tr}$ is the sum of the diagonal entries. All these matrices have determinant 1. The identity $X^2-(\operatorname{tr}X)X+I=0$ gives
$\operatorname{tr}(X^2Y)=(\operatorname{tr}X)\operatorname{tr}(XY)-\operatorname{tr}Y$; using $Y^2$ gives the right child. Thus one third of the trace gives exactly the recursive label. Counting factors under a split proves that the matrix for $aU+bV$ uses $a$ factors $X$ and $b$ factors $Y$. At the first edge it uses $q-p$ copies of $E$ and $p$ copies of $G$.

A matrix with determinant 1 and trace $3m$ has two positive eigenvalues, the factors by which it stretches vectors in its two eigenvector directions. Let $Q_m$ be the larger and $L_m$ its natural logarithm. Define the height $F$ on a nonzero primitive vector in the sector and on positive integer multiples by
\begin{equation}
 Q_m=\frac{3m+\sqrt{9m^2-4}}2,\quad L_m=\log Q_m,\quad
 F(p,q)=L_{M_{\tfrac pq}},\quad F(np,nq)=nL_{M_{\tfrac pq}} .
 \label{eq:height}
\end{equation}
Raising the matrix to the $n$th power establishes the last formula and the factor counts also for multiples. Both $m\mapsto Q_m$ and the natural logarithm are strictly increasing, so equality of heights at primitive sites is equivalent to equality of labels.

\input{widening}

\section{How accurately does a cell predict a height?}
\label{sec:cell}
Call the endpoint labels $u,v$, the mediant label $h$ and the opposite label $o$. Zagier's bound on the change of height at a split is a precursor to the following estimate \cite[Lemma~2]{zagier}. For a whole terminal cell we need an error that tracks how many copies of the less frequent endpoint occur. For positive integer weights we prove
\begin{equation}
 0\leq aL_u+bL_v-F(aU+bV)
 <\frac{24}{5h^2}\min(a,b)\quad(a,b\in\mathbb Z_{>0}).
 \label{eq:interp}
\end{equation}
The error is zero on either boundary ray. Figure~\ref{fig:interp} illustrates the error on the first edge, where it is large enough to see. Increasing $h$ reduces the error as $1/h^2$.

\fig{v6_Interpolation}{Error of the linear prediction on the first cell. Each green point is a reduced fraction with $q\leq60$. The vertical difference is divided by $q$. The orange point represents the value 5. The dashed curve is the proved upper bound from \eqref{eq:interp}.}{Measured interpolation errors on the root cell lie beneath a triangular error envelope and vanish at each endpoint.}{fig:interp}

\textbf{Proof.} Work in coordinates where the matrix $Y$ for $V$ is diagonal with entries $Q_v,Q_v^{-1}$. Call the diagonal entries of $X$ in these coordinates $z,\bar z$. From the traces of $X$ and $XY$ we have
\begin{equation}
 z=\frac{3h-3u/Q_v}{Q_v-Q_v^{-1}},\quad
 z+\bar z=3u,\quad z\bar z=1+\frac4{9v^2-4},\quad
 2z-3u=\frac{3(h-o)}{Q_v-Q_v^{-1}}>0 .
 \label{eq:z}
\end{equation}
For the product identity, multiply the expressions for the two diagonal entries. The numerator simplifies to $9(3uvh-h^2-u^2)=9v^2$ by \eqref{eq:markov}. The denominator is $9v^2-4$. Both $z$ and $\bar z$ are positive because their sum and product are positive. Since $\det X=1$, its off-diagonal entries have product $z\bar z-1>0$. Rescaling the two basis vectors, and choosing their signs, makes those entries equal and positive while keeping $Y$ diagonal. Both matrices are now symmetric with positive eigenvalues. Their operator norms (largest possible length multipliers) are $Q_u,Q_v$.

In a product with $a$ factors $X$ and $b$ factors $Y$, the upper-left entry is at least $z^aQ_v^b$. One contribution stays in the first row and column at every multiplication, and the other contributions are nonnegative. The larger eigenvalue of a nonnegative two-by-two matrix is at least its upper-left entry by the quadratic formula. The operator norm of a product is at most the product of its factors' norms. Taking logarithms gives
\begin{equation}
 a\log z+bL_v\leq F(aU+bV)\leq aL_u+bL_v .\label{eq:matrixbound}
\end{equation}
The relations $Q_u+Q_u^{-1}=3u$ and \eqref{eq:z} imply $(Q_u-z)(z-Q_u^{-1})=4/(9v^2-4)$. Also $z>3u/2$ and $Q_u^{-1}\leq Q_1^{-1}<1/2$, so $z-Q_u^{-1}>u$. Consequently
\begin{equation}
 0<\log(Q_u/z)\leq (Q_u-z)/z
 <\frac8{3(9v^2-4)u^2}\leq\frac8{15u^2v^2}<\frac{24}{5h^2}.
 \label{eq:err}
\end{equation}
The last inequality uses $h=3uv-o<3uv$. This proves an upper bound with factor $a$. Interchanging the endpoints leaves the mediant trace unchanged because $\operatorname{tr}(XY)=\operatorname{tr}(YX)$. Diagonalizing $X$ gives the same bound with factor $b$, proving \eqref{eq:interp}.

\section{From a possible equality to a short vector}
\label{sec:lattice}
The mesh splits a cell when $h\leq H_0$ and retains it otherwise. Splitting preserves the union of the intervals. Child labels strictly increase, so the search terminates for each finite $H_0$. In the large run $H_0=10^{36}$. All 1,273 final cells have $h>H_0$. For each vertex $i$ we store its fraction and a rounded integer $c_i$. The rounding is certified at scale $T=10^{69}$:
\begin{equation}
 |c_i-TL_{m_i}|<0.51 . \label{eq:round}
\end{equation}
Section~\ref{sec:logs} describes how to verify this without calling a floating-point logarithm.

Choose two cells; a cell can be paired with itself. List their distinct endpoints once. This gives $k=2,3$ or 4 vectors $U_i=(p_i,q_i)$. Express sites $P,P'$ in their respective endpoint bases. Subtract their weights, writing $z_i$ for the difference at vertex $i$. Figure~\ref{fig:lattice} shows this subtraction on two adjacent cells. If both denominators are at most $R$, we have
\begin{equation}
 P-P'=\sum_i z_i U_i,\qquad
 \sum_i|z_i|\leq2R,\qquad
 \sum_i(q_i z_i)^2\leq2R^2.\label{eq:budget}
\end{equation}
Indeed the positive part of $(q_i z_i)$ sums to at most the denominator of $P$, and the absolute negative part sums to at most that of $P'$. Squaring the sum of each part bounds the sum of its squares. Every $q_i\geq1$.

\fig{v6_Lattice_Test}{Top, the shared endpoint cancels when the two weight lists are subtracted. Bottom, the squared length required by equality, divided by $R^2$, is below 3.046. The smallest applicable projection in the large mesh at $R=10^{17}$ is above 4.779. The full computation checks this separation on every pair of cells.}{The example compares the sites one third and two thirds. A second panel shows the separation between the analytic upper bound and the computed lower bound.}{fig:lattice}

For a site, the two weights sum to at most $R$, so their minimum is at most $R/2$. The errors in \eqref{eq:interp} have the same sign. When subtracting the predictions, their difference in absolute value is at most the larger error. With $F(P)=F(P')$, rounding adds at most $0.51\sum|z_i|$. Both profiles set $T/H_0^2=10^{-3}$. Interpolation therefore costs at most $0.0024R$ in the scaled last coordinate, and rounding costs at most $1.02R$. Together these give
\begin{equation}
 \left|\sum_i c_i z_i\right|\leq
 \left(\frac{12T}{5H_0^2}+1.02\right)R
 =\frac{639}{625}R=1.0224R .\label{eq:last}
\end{equation}
The vector made of the $k$ quantities $q_i z_i$ followed by $\sum c_i z_i$ belongs to the lattice with rows $(q_i e_i,c_i)$, where $e_i$ has a single 1 in position $i$. Its squared length is at most
\begin{equation}
 \left(2+\left(\frac{639}{625}\right)^2\right)R^2
 =\frac{1{,}189{,}571}{390{,}625}R^2 . \label{eq:norm}
\end{equation}
Distinct sites force nonzero displacement $\sum z_iU_i$. This last test matters. Integer relations among endpoint vectors can yield short lattice vectors with zero displacement. Such a vector cannot represent two different sites.

\textbf{Certifying a lower bound.} Lattice basis reduction seeks a more convenient list of generators. The checker uses the Lenstra--Lenstra--Lov\'asz algorithm with parameter $3/4$ \cite{lll}. Its row operations swap two rows or subtract an integer multiple of one from another. Each operation has an integer inverse, so the output generates exactly the input lattice. The lower bound is then calculated afresh from the resulting rows $B_1,\ldots,B_k$. Let $D_0=1$ and let $D_j$ be the determinant of the square table of pairwise dot products of the first $j$ rows. Successive squared perpendicular lengths are
\begin{equation}
 \|B_j^{\perp}\|^2=D_j/D_{j-1}. \label{eq:proj}
\end{equation}
Indeed subtracting projections along earlier rows makes the rows orthogonal without changing their spanned volume; the determinant of the dot-product table is the square of that volume. In any integer combination, take the last row $j$ with nonzero multiplier. Project perpendicular to all preceding rows. The surviving component has squared length at least $D_j/D_{j-1}$.

Recover each row's $z_i$ by dividing its $i$th coordinate by $q_i$. Skip a row only while \emph{all} rows examined so far have zero displacement. A combination ending in this prefix has zero displacement. As soon as one row has nonzero displacement, check each remaining projection, including any later row of zero displacement. Taking the smallest integer floor among all the projections checked on all cell pairs gives a lower bound $B$ on the squared length of \emph{every} vector of nonzero displacement. If $B$ exceeds \eqref{eq:norm}, equality is impossible.

\textbf{What happens if we keep every short vector?}
Figure~\ref{fig:ablation} shows why the displacement matters. At the right boundary of the large mesh the adjacent cells meet at $47/48$. Its two neighbors are $46/47$ and $1/1$. Adding their coordinate vectors gives $(47,48)$. The stored integers also satisfy $c_{46/47}+c_{1/1}=c_{47/48}$ exactly. In vertex-ID order the weights $(-1,1,1)$ give the nonzero lattice vector $(-48,1,47,0)$. Its squared length is 4,514, yet its displacement is zero. A test using the shortest vector of the whole lattice cannot clear the equality ceiling even at $R=39$ on this pair. Checking only the relevant projections gives a lower bound above $6.63\times10^{70}$ for the same pair.

\fig{v8_Displacement_Test}{Two adjacent cells of the large mesh, shown in fraction order. The middle endpoint is the sum of its neighbors in Farey coordinates, and their rounded logarithms satisfy the same identity. The right panel compares squared quantities at $R_0=10^{17}$. A vector of squared length 4,514 leaves the site fixed. Every vector that moves the site has squared length above the equality ceiling.}{The fractions 46/47, 47/48 and 1/1 form two cells. On a logarithmic scale the zero-displacement length squared is 4,514, the equality ceiling is about 3.05 times ten to the 34, and the applicable lower bound exceeds 6.63 times ten to the 70.}{fig:ablation}

A direct integer test counts how often this obstruction occurs on neighboring cells. For three consecutive endpoint vectors $U,V,W$, the coefficients $\det(V,W),\det(W,U),\det(U,V)$ give a relation with zero displacement. At the initial test radii in Table~\ref{tab:mesh}, this relation has squared length at or below the equality ceiling on 290 of 574 adjacent pairs in the small mesh and 618 of 1,272 in the large mesh. These are lower bounds on the number of pairs that length alone cannot certify. The comparison examines only adjacent cells and one explicit relation per pair.

\section{Integer arithmetic and program structure}
\label{sec:logs}

Algorithm~\ref{alg:sector} gives the full loop. Each profile fixes the cutoff, scale and initial test radius. The mesh routine starts with the boundary edge on a stack. It removes one edge, computes $h=3uv-o$, and either stores that cell or pushes its two children. Before the pair loop a separate audit reconstructs every endpoint by matrix products, sorts the exact fractions, checks adjacency and determinant 1, and verifies the cutoffs and rounded logarithms.
\begin{algorithm}[htbp]
\caption{Lower bound for every nonzero displacement through denominator $R$}\label{alg:sector}
\begin{algorithmic}[1]
\Require Validated mesh with $m$ cells, vertex data $(p_i,q_i,c_i)$ and error bound \eqref{eq:last}
\State $B\gets+\infty$, $\mathrm{pairs}\gets0$
\For{$i=0,\ldots,m-1$}
  \For{$j=i,\ldots,m-1$}
    \State Merge the endpoint IDs of cells $i,j$ and form the rows $(q_s e_s,c_s)$.
    \State Reduce these rows with integer swaps and row subtractions.
    \State Verify that the returned rows generate the input lattice.
    \State Recompute $D_0,\ldots,D_k$ from the resulting rows; $\mathrm{active}\gets\mathrm{false}$.
    \For{$s=1,\ldots,k$}
      \State $\mathrm{active}\gets\mathrm{active}$ or (row $s$ has nonzero Farey displacement)
      \If{$\mathrm{active}$}
        \State $B\gets\min(B,\lfloor D_s/D_{s-1}\rfloor)$; retain the IDs if the minimum decreases.
      \EndIf
    \EndFor
    \State $\mathrm{pairs}\gets\mathrm{pairs}+1$
  \EndFor
\EndFor
\State Verify $\mathrm{pairs}=m(m+1)/2$ and successful completion of every assigned group.
\State \Return $B$. Certify $R$ if $390{,}625 B>1{,}189{,}571R^2$.
\end{algorithmic}
\end{algorithm}
A failed inequality is inconclusive at the proposed radius. The parallel implementation records a local floor in each group, then takes their minimum. Section~\ref{sec:rank} turns a successful radius into an initial numerical rank.

\textbf{Enclosing a logarithm.} On a grid of step $1/G_0$, the integer square root of $(9m^2-4)G_0^2$ brackets the radical between two consecutive grid points. Divide the resulting endpoints for $Q_m$ by a common power $2^s$. The reduced argument $y$ is near $[1,2]$. For exact $1\leq y\leq2$, $t=(y-1)/(y+1)\leq1/3$, and
\begin{equation}
 \log y=2\sum_{j=0}^{J-1}\frac{t^{2j+1}}{2j+1}+E_J,\qquad
 0\leq E_J\leq\frac{2t^{2J+1}}{1-t^2}.
 \label{eq:series}
\end{equation}
This identity follows by integrating the geometric series for $2/(1-t^2)$. Round each lower endpoint down and each upper endpoint up in integer division. The generator checks its upper bound for $t$ is less than $1/2$, which also permits the tail bound $3t^{2J+1}$ with outward rounding. Compute $\log 2$ the same way at $t=1/3$ and add $s\log 2$. The small and large generators use $(G_0,J)=(10^{80},80)$ and $(10^{110},120)$, respectively. An independent audit uses binary grids and trace products, which exercises a second way to reconstruct both the labels and their scaled logarithms.

\textbf{What must be trusted.} The reducer and checker use arbitrary-size integers. Final Gram determinants are rebuilt by integer elimination of the kind described by Bareiss \cite{bareiss}, with exact divisibility checked at each division. Their signs and the inequalities for the projection ratios are tested by integer multiplication. The checker verifies the basis itself. For each returned row it divides the first coordinates by their $q_i$, requiring exact division, then uses those quotients to rebuild the last coordinate from the $c_i$. This proves membership in the input lattice. The input rows are the diagonal matrix with diagonal $q_i$ followed by the column $c_i$. Its squared volume is the sum of the squares of its $k$-column minors,
\[
  \left(\prod_i q_i\right)^2+\sum_i\left(c_i\prod_{\ell\ne i}q_\ell\right)^2 .
\]
The final Gram determinant must equal this number. To see why this suffices, write the new rows as $U$ times the old rows. Membership makes $U$ an integer matrix. Squared volume changes by $(\det U)^2$, so equality forces $\det U=\pm1$. The inverse of $U$ then also has integer entries. These checks cover both directions of lattice membership regardless of how the reducer chose its rows. A digest of a file lets a reviewer detect changed bytes. Logical coverage comes from the adjacency checks, integer enclosures, projection tests and complete loop over cell pairs.

\textbf{Use of AI in the research.} OpenAI ChatGPT assisted in developing the mathematical arguments, writing and revising the C++ and Python programs, running checks, generating figures, locating literature and drafting the article. During internal review it also helped implement a second certificate checker and a separate rank calculation. Both use exact arithmetic. The accompanying sources, inputs and run records give the evidence for the numerical claims. These checks were developed within this project and share the original mathematical model.

\textbf{Work and storage.} For $m$ terminal cells there are $m(m+1)/2$ unordered pairs. Each uses at most four rows in five coordinates. Holding the mesh takes storage proportional to $m$ vertex records, plus a fixed number of arbitrary-size integers per active pair. Integer bit lengths, and the number of row reductions needed, affect time. There is no proved rule here that predicts the successful $R$ from $H_0$. The program measures $B$ before accepting a radius. Parallel workers divide the left cell IDs by their remainders on division by the number of workers. For each assigned left ID $i$ they visit every right ID $j\geq i$. This partitions all pairs exactly once.
\section{Turning the denominator bound into numerical ranks}
\label{sec:rank}
The computation on the large mesh returns the following integer $B$. With the exact constant from \eqref{eq:norm}, the largest integer $R$ passing the strict test used here is
\begin{align}
 B&=47{,}799{,}331{,}598{,}423{,}787{,}226{,}561{,}328{,}339{,}550{,}129,\label{eq:B}\\
 R&=\left\lfloor\sqrt{\left\lfloor\frac{390{,}625B-1}{1{,}189{,}571}\right\rfloor}\right\rfloor
 =125{,}284{,}038{,}727{,}999{,}721.\label{eq:R}
\end{align}
Thus different sites with $q\leq R$ have different labels. A possible second occurrence at $q>R$ still has to be ruled out to make a statement about numerical rank.

\textbf{No smaller value can enter from beyond the cutoff.}
The matrix $G$ in \eqref{eq:seed} dominates $E$ entry by entry. Replacing each of the $q$ nonnegative factors in a boundary word by $E$ can only decrease the product entry by entry. Its trace is at least $\operatorname{tr}(E^q)=Q_1^q+Q_1^{-q}$. Since $x+x^{-1}$ increases for $x\geq1$, the height at every site satisfies the first inequality below. Applying \eqref{eq:matrixbound} at the boundary gives the second:
\begin{equation}
 qL_1\leq F(p,q)\leq(q-p)L_1+pL_2. \label{eq:sandwich}
\end{equation}
Hence every Markov number satisfying the following height cutoff occurs at just one site, even when compared against \emph{all} denominators:
\begin{equation}
 L_M\leq RL_1
 \quad\Longleftrightarrow\quad
 3M\leq Q_1^R+Q_1^{-R},\qquad Q_1=(3+\sqrt5)/2 . \label{eq:heightcut}
\end{equation}
The cutoff is an exact expression whose decimal expansion the algorithm never has to store.

\textbf{Counting four triangles under one height.}
Let $N(H)$ count the primitive sites whose height is at most the integer $H$. We use $H$ for a height and $T$ for the logarithm rounding scale in \eqref{eq:round}. Five rays split the full sector into four pieces:
\[
\begin{array}{c|ccccc}
 \text{ray }p/q&0/1&1/3&1/2&2/3&1/1\\
 \text{Markov value}&1&13&5&29&2 .
\end{array}
\]
Every adjacent pair of rays has determinant of magnitude one. An interior point in one piece therefore has the unique form $aU+bV$ with positive integers $a,b$. The determinant also implies that the point is primitive exactly when $\gcd(a,b)=1$. If $u,v$ are the endpoint labels, \eqref{eq:matrixbound} puts the point under height $H$ whenever
\begin{equation}
    aL_u+bL_v\leq H .\label{eq:triangle}
\end{equation}
Figure~\ref{fig:prefix} shows the four triangles at height $H=20$ and follows the site $5/12$ into one of them. In the coordinates $a,b$, the inequality describes a triangle. Counting only positive weights excludes the shared rays and prevents double counting. Every counted site contributes a distinct numerical value when $H\leq R L_1$. Every site with a smaller value also has height at most $H$, hence denominator at most $R$, by \eqref{eq:sandwich}. This is where a count of sites becomes a guarantee about consecutive numerical ranks.

\fig{v8_Four_Triangles}{Four triangles at the example height $H=20$. The ray $U$ has outer vertex $(H/L_u)U$. The right panel redraws the sector between $1/3$ and $1/2$ in its endpoint weights. A filled dot has coprime positive weights and satisfies $aL_{13}+bL_5\leq H$. For example, $2(1,3)+3(1,2)=(5,12)$ contributes the site $5/12$. Crosses mark pairs with a common factor.}{Four shaded triangles meet along the five marked fraction rays. For the highlighted sector, a second plot shows coprime weights as circles and shared factors as crosses. The weights two and three give the fraction five twelfths.}{fig:prefix}

\textbf{A counting bound with a finite error.}
Fix one piece and put $\alpha=L_u$, $\beta=L_v$. Let $C(t)$ count all positive integer pairs in $\alpha a+\beta b\leq t$, including pairs with a common factor. The continuous triangle has area $A(t)=t^2/(2\alpha\beta)$. Give $(a,b)$ the unit square lying immediately below it and to its left. These squares fit in the triangle. They cover the triangle at $t-\alpha-\beta$ up to edges of area zero, because rounding each coordinate up adds at most $\alpha+\beta$. Taking the smaller area to be zero when $t<\alpha+\beta$ gives
\begin{equation}
 0\leq A(t)-C(t)\leq t(1/\alpha+1/\beta) .\label{eq:count}
\end{equation}

A divisor $d$ receives weight $\mu(d)$, equal to 1 for $d=1$, zero if a prime square divides $d$, and $(-1)^j$ if $d$ is a product of $j$ different primes. Summing these weights over the common divisors of $(a,b)$ gives 1 if the pair is coprime. For a pair with $j>0$ common prime factors it gives $(1-1)^j=0$. The exact coprime count in this triangle is therefore $\sum_{d=1}^{H}\mu(d)C(H/d)$. Terms beyond $H$ vanish because $\alpha+\beta>1$.

Replace each $C(H/d)$ by its area. Equation~\eqref{eq:count} bounds the total error by $H(1/\alpha+1/\beta)(1+\ln H)$, using $\sum_{d=1}^{H}1/d\leq1+\ln H$. Extending the resulting area sum beyond $H$ costs at most $H/(2\alpha\beta)$ since $\sum_{d>H}d^{-2}\leq1/H$. Finally define $\zeta(2)=\sum_{d\geq1}d^{-2}$. Multiplying this series by $\sum_{d\geq1}\mu(d)/d^2$ gives 1 by the divisor identity. Both series converge absolutely. Hence the coprime count in this piece is at least
\begin{equation}
 \frac{H^2}{2\alpha\beta\,\zeta(2)}
  -H(1/\alpha+1/\beta)(1+\ln H)-\frac{H}{2\alpha\beta}.
 \label{eq:mobius}
\end{equation}

\textbf{Checking the constants.}
In ray order the five $L_m$ lie strictly between $s$ and $s+10^{-6}$, where
\[
   s=0.962423,\quad 3.662903,\quad 2.703575,\quad 4.465775,\quad 1.762747 .
\]
To verify an endpoint $x$, compare $3m/2$ with $(e^x+e^{-x})/2$, which increases for $x>0$. The even powers through $x^{48}/48!$ give a lower bound. Adding twice the next term gives an upper bound, since all later ratios are below $1/2$ for $0\leq x\leq5$. The code uses rational numbers for both comparisons. For the area coefficient, it rounds the first 1,000 terms of $\zeta(2)$ upward to a grid of step $10^{-12}$ and adds $1/1000$ for the tail. It uses the upper logarithm bounds in the leading term and the lower bounds in the error terms. For $2\leq H\leq2\cdot10^{17}$ one has $\ln H<40$, verified by summing the first 100 terms of $e^{40}$. Summing the four instances of \eqref{eq:mobius} with these rational bounds proves
\begin{equation}
    N(H)>\frac{1{,}807{,}067}{10{,}000{,}000}H^2-430H.
    \label{eq:rankcalc}
\end{equation}
The coefficient of $H^2$ is rounded down and the coefficient of the error is rounded up. Each rounding weakens the bound in a known direction.

Take $H=\lfloor 962{,}423R/10^6\rfloor=120{,}576{,}240{,}404{,}717{,}675$. Then $H<RL_1$. The right side of \eqref{eq:rankcalc} is exactly
\[
  \frac{42{,}035{,}644{,}874{,}702{,}372{,}307{,}919{,}772{,}958{,}547{,}376{,}883}{16{,}000}.
\]
Since $N(H)$ is an integer \emph{strictly above} this fraction, its floor plus one gives \eqref{eq:rank}. Every site used in this lower bound lies strictly inside one sector. A separate routine replaces the logarithms by rational upper bounds, counts the early divisor contributions by exact floor sums, and bounds the remaining terms separately. Its lower bound on the four triangles exceeds the integer in \eqref{eq:rank}. A further check rebuilt the five heights from matrix products, bounded their logarithms using \eqref{eq:series} and controlled the harmonic sum in blocks $2^j\leq d<2^{j+1}$. It reproduced the strict fraction above with the same rounded constants.

\textbf{Comparison with a single triangle.}
The older calculation bounds the entire sector at once using $L_2<(11/6)L_1$. This follows by comparing the traces $Q_2^6+Q_2^{-6}=39{,}202$ and $Q_1^{11}+Q_1^{-11}=39{,}603$. The recurrence $s_0=2$, $s_1=3m$, $s_{j+1}=3ms_j-s_{j-1}$ gives both numbers. Equation~\eqref{eq:sandwich} then includes every reduced site with $6q+5p\leq6R$. Writing $a=q-p$ and $b=p$ gives the single triangle $6a+11b\leq6R$. The companion checker counts its positive pairs by summing over $b$, applies divisor weights through 10,000, and bounds the omitted contribution in absolute value by $\lfloor3R^2/(11\cdot10{,}000)\rfloor$ using the triangle's area. Including the two boundary sites gives $2.601956\ldots\times10^{33}$ initial ranks. Splitting the sector at the three interior rays improves the height approximation. The single-triangle and four-triangle counts use the same lattice floor and denominator radius.

\section{Reproduction, cost and checks}
\label{sec:runs}
Table~\ref{tab:mesh} presents two complete runs. For the smaller mesh the same rounding and interpolation constants apply since $T/H_0^2=10^{-3}$ in both profiles. The core C++ checker first tests the historical conservative threshold $4R_0^2$ at the indicated $R_0$. It also returns the actual minimum $B$, and passes this measured value directly to the integer radius and rank calculations. A separately written checker then examines every pair again.
\begin{table}[htbp]\centering
\caption{Release 9 runs on Linux with eight workers. The CPU time sums the eight workers. The total time runs from compilation through the numerical rank calculation. Concurrent workloads affect elapsed times.}\label{tab:mesh}
\small\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.2}
\begin{tabular}{lrr}\toprule
Quantity & Small mesh & Large mesh\\\midrule
Cell cutoff $H_0$ & $10^{24}$ & $10^{36}$\\
Logarithm scale $T$ & $10^{45}$ & $10^{69}$\\
Initial test radius $R_0$ & $10^{11}$ & $10^{17}$\\
Vertices / cells & 576 / 575 & 1,274 / 1,273\\
Largest vertex denominator & 57 & 86\\
Largest stored $c_i$ (bits) & 156 & 236\\
Cell pairs checked & 165,600 & 810,901\\
Pairs beginning with zero displacement & 2,678 & 5,888\\
Unresolved & 0 & 0\\
Mesh input size (bytes) & 35,153 & 109,387\\
Checker elapsed time (s) & 9.11 & 81.44\\
Checker CPU time (s) & 58.17 & 564.65\\
Largest individual worker peak (KiB) & 13,312 & 13,440\\
End-to-end elapsed time (s) & 11.40 & 83.93\\\bottomrule
\end{tabular}
\end{table}

The large run used an x86-64 Linux environment on an Intel Xeon Platinum 8573C, Python 3.12.16, GCC 14.2.0 and GMP 6.3.0. Its elapsed times in seconds were 1.68 for compilation, 0.40 for mesh generation, 0.39 for the independent input audit and 81.44 for the lattice tests. Per-worker memory includes the process runtime and can include the footprint inherited at startup. Elapsed times depend on machine load. The pair-stage time excludes the rank calculation, which is included in the end-to-end measurement. The raw group outputs, full mesh inputs, digests and machine-readable run summaries accompany the software. The eight large groups range from 100,806 to 101,920 pairs. Their counts sum to 810,901.

Of the 810,901 large-mesh pairs, 1,273 have two distinct endpoints, 1,272 have three, and 808,356 have four. The smallest tested floor on the small mesh was $61{,}264{,}291{,}808{,}015{,}120{,}368{,}682$. On the large mesh it was \eqref{eq:B}. A second, short Python program uses rational arithmetic to recheck each reported minimizing pair. For the large mesh these are cell IDs 791 and 1095 (counted from zero), with intervals $[1/4,18/71]$ and $[6/73,1/12]$ in increasing order. The first reduced row has squared length exactly $B$ and nonzero displacement. This spot check makes the limiting case accessible. Establishing the minimum over the whole sector requires the full pair loop.

Figure~\ref{fig:groups} shows how close each group comes to the equality ceiling. The smallest of the eight values controls the theorem.
\fig{v6_All_Pair_Groups}{Each marker is the smallest tested squared projection floor in one group, divided by $R_0^2$ with $R_0=10^{17}$. The dashed line shows $2+1.0224^2$, the maximum permitted by equality. Group 7 supplies the limiting value at cell pair $(791,1095)$.}{The minima for eight groups all lie above the horizontal equality ceiling. Group seven is closest, at about 4.78 times the squared test radius.}{fig:groups}

\textbf{Direct enumeration for comparison.}
Our reference program evaluates every reduced fraction through a small denominator bound, using the exact integer recurrence and a set of previously seen labels. A hash match is resolved by equality of the full integers. It independently checks the number of visited sites by counting reduced numerators for each denominator with Euler's totient function. Table~\ref{tab:baseline} reports all sites including the two boundaries. It illustrates the cost of storing individual labels and offers a short direct check on the indexed problem. The cell algorithm also handles integer multiples of primitive vectors, discussed below.
\begin{table}[htbp]\centering
\caption{Direct enumeration, single-process reference measurements on the same Linux machine. Times are medians of three runs, memory is the largest observed process peak. No duplicate maximum was found.}\label{tab:baseline}
\small\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.2}
\begin{tabular}{rrrrr}\toprule
$q$ limit&Sites&Maximum label (bits)&Elapsed (s)&Peak (KiB)\\\midrule
100&3,045&252&0.055&10,624\\
300&27,399&761&0.144&13,140\\
1,000&304,193&2,541&0.659&78,988\\
1,500&684,183&3,812&1.642&244,376\\\bottomrule
\end{tabular}
\end{table}

\textbf{Reproducing the certificate.} Starting from the boundary fractions, the full run rebuilds and audits the mesh, checks every pair, and converts the smallest squared projection it finds into a denominator radius and a numerical rank. The user manual accompanying the software \cite{software} gives the replay steps and expected results for each mesh. Tests change a rounded logarithm, remove an interval and repeat an edge. The checker rejects each damaged input.

\textbf{Checking the proposed bases independently.} A C++ program proposes an integer change of basis for each cell pair. A Python consumer generates the expected pair IDs itself, rejects missing or extra records, requires determinant $+1$ or $-1$, and rebuilds each basis from the original vertices. It expands each Gram determinant by cofactors and recomputes the displacement before taking a projection floor. It reproduced the minimum and its witness on all 165,600 small pairs and all 810,901 large pairs. Tests also supply a singular basis, a change with determinant of magnitude two, missing records and misordered records. This implementation shares the input mesh and candidate reducer with the production implementation. Both complete replays were run within this project on Linux.

\section{Other questions the calculation answers}
\textbf{Relative spacing on the Markov surface.} The argument worked with all integral vectors in the cells, including multiples of primitive vectors. For two distinct such vectors with denominators at most $r$, subtract the errors in \eqref{eq:last} before setting their heights equal. The squared norm is at least $B$, while the first coordinates contribute at most $2r^2$. Thus, when $2r^2\leq B$ and the right-hand side is positive,
\begin{equation}
 |F(P)-F(P')|\geq\frac{\sqrt{B-2r^2}-(639/625)r}{10^{69}} .\label{eq:spacing}
\end{equation}
At $r=10^{17}$ this exceeds $6.44\times10^{-53}$. In particular this separates $n\log Q_{M_{\tfrac pq}}$ from $n'\log Q_{M_{\tfrac {p'}{q'}}}$ whenever their scaled vectors differ and both scaled denominators meet the limit. A user can request an exclusion of exact equality, or use the positive margin as a bound on near-equality. The numerical size of the margin is sensitive to the chosen mesh and scale.

\textbf{Spacing between products of 2 and 3.}
The program accepts two integer bases, an exponent limit and a rounding scale. It reports a lower bound only when its projection and rounding tests prove a positive gap. As a benchmark, we apply the same integer logarithm and projection routines to the products $2^a3^b$ with $a,b\geq0$ and $a+b\leq10^8$. Their distinctness already follows from prime factorization. The computational question here asks \emph{how close} two products can be on a logarithmic scale. Across $5{,}000{,}000{,}150{,}000{,}001$ exponent pairs, two rounded logarithms and one lattice with two rows suffice. The rows are $(1,0,c_2)$ and $(0,1,c_3)$ at scale $10^{17}$. The integers $c_2=69{,}314{,}718{,}055{,}994{,}531$ and $c_3=109{,}861{,}228{,}866{,}810{,}969$ have absolute scaled errors below $0.06$ and $0.14$. With exponent differences $u,v$, the first two coordinates contribute at most $2(10^8)^2$. The least squared projection floor is $122{,}226{,}623{,}574{,}123{,}006$. Subtract those two coordinate squares, take a square root rounded down, and subtract the rounding allowance. This gives
\begin{equation}
 |\log x-\log y|>\frac{319{,}728{,}984-0.20\cdot10^8}{10^{17}}
 =2.99728984\times10^{-9}\qquad(x\ne y).\label{eq:powers}
\end{equation}
A direct two-dimensional check supplies a benchmark. Let $(u_0,v_0)=(-85{,}137{,}581,53{,}715{,}833)$ and let $g_0=u_0\log2+v_0\log3$. The binary enclosure gives $3.4725888676041\times10^{-9}\leq g_0\leq3.4725888676042\times10^{-9}$. For a strictly smaller nonzero gap, eliminating $\log3$ gives $|uv_0-u_0v|\log2<(v_0+10^8)g_0<0.534<\log2$. The integer determinant must vanish. Since $\gcd(u_0,v_0)=1$, the difference is an integer multiple of $(u_0,v_0)$, contrary to a smaller positive gap. The pair $2^{85{,}137{,}581},3^{53{,}715{,}833}$ is feasible. The general calculation in \eqref{eq:powers} therefore attains more than 86\% of the exact minimum, using the same arithmetic components as the Markov checker. With bases 2 and 5, exponent limit 1,000 and scale $10^{11}$, the program certifies a log spacing greater than $258{,}841/10^{11}$ over 501,501 products. With bases 2 and 4 and exponent limit at least two, the exponent pairs $(2,0)$ and $(0,1)$ represent the same product. A valid positive separation of all exponent pairs is then impossible.

\textbf{Limits.} Outside the certified numerical segment a repeated Markov maximum remains possible. The program need not produce a positive margin for a larger radius. For example, the limiting vector at cells 791 and 1095 has last coordinate of magnitude $176{,}115{,}597{,}628{,}177{,}130$. Even at $R+1$ it violates the independent bound \eqref{eq:last}. Thus the first failed length test gives no evidence of an equal pair. Extending the calculation calls for new cell parameters or a sharper analytic error estimate, followed by another complete verification. The rank bound in \eqref{eq:rank} counts coprime sites inside four triangles. The exact last numerical rank satisfying \eqref{eq:heightcut} remains unknown.

\section*{Software availability}
The software, user manual and verification data accompany this article \cite{software}. Readers can consult the author's Markov research archive for future releases \cite{updates}. The prior trillion-value software is a separate public deposit \cite{trillion}. The author is an independent researcher in St. Louis, Missouri, and received no external funding.

%% file: widening.tex
\subsection{The question that motivated the algorithm}
\label{sec:widening}
\newcounter{wideningbase}
\setcounter{wideningbase}{\value{equation}}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{wideningbase}\alph{equation}}
\renewcommand{\theHequation}{widening.\arabic{equation}}
The author began by asking how the width difference between two Markov snake graphs with the same numerator affects the ratio of their matching counts. Figure~\ref{fig:widening} shows what one such comparison looks like. A snake graph is a chain of square tiles joined along edges. A \emph{perfect matching} selects edges so that each vertex belongs to exactly one selected edge. For a reduced address $r/s$ in the interior, the Markov snake graph has $2s-1$ tile columns, spans $2r-1$ tile rows, and has exactly $M_{\tfrac rs}$ perfect matchings \cite[Sec.~4.2]{canakci}\cite[Def.~4.1 and Thm.~4.2]{rabideau}. Equal numerators fix the vertical extent. One unit of denominator difference gives two columns of width difference.

Fix distinct interior sites $p/q$ and $p'/q'$ with values $M$ and $M'$. At each site take the parent with the smaller Markov value, at address $x/y$ or $x'/y'$, respectively. Starting at that parent, repeatedly take the mediant with the fixed site. After $n$ and $n'$ steps the two addresses are
\begin{equation}
 \frac{np+x}{nq+y},\qquad \frac{n'p'+x'}{n'q'+y'}.
 \label{eq:widen-sites}
\end{equation}
Write $a_n$ and $a'_{n'}$ for their matching counts. Choose steps giving the same numerator $N=np+x=n'p'+x'$. Such matches exist exactly when $g=\gcd(p,p')$ divides $x'-x$. From one match, advancing the two indices by $p'/g$ and $p/g$ gives the next. Let $W=(n'q'+y')-(nq+y)$ be the signed denominator difference, in the same order as the logarithm of the ratio $a'_{n'}/a_n$.

On the first arm the Markov replacement gives $a_{n+1}=3Ma_n-a_{n-1}$. Its two growth factors are $Q_M$ and $Q_M^{-1}$. Since the counts are positive integers, the growing term has positive multiplier. Hence $\ln a_n-n\ln Q_M$ stays bounded, and likewise on the second arm. Each advance between matches changes $W$ by $(q'p-qp')/g$. Over many advances the bounded terms disappear after division by $W$. The limiting matching-count factor $K$ per unit of denominator difference therefore satisfies
\begin{equation}
 \ln K=\lim_{N\to\infty}\frac{\ln(a'_{n'}/a_n)}{W}
      =\frac{p\ln Q_{M'}-p'\ln Q_M}{q'p-qp'} .
 \label{eq:widen-general}
\end{equation}
The limit runs along the matched numerators. The original comparison used $1/13$ and $7/8$. Its two arm addresses are $(7t+1)/(91t+14)$ and $(7t+1)/(8t+1)$ for $t=0,1,\ldots$. For their fixed values $196{,}418$ and $195{,}025$, \eqref{eq:widen-general} gives $K\approx2.61316929$. The smaller example in Figure~\ref{fig:widening} makes every tile visible.

\fig{v7_Snake_Graph_Widening}{Starting from the smaller parents $0/1$ and $1/2$, the arms at $1/3$ and $2/5$ reach $3/10$ and $3/7$ after three steps and one step, respectively. The thick green edges form one perfect matching in each graph. Both graphs span five rows. Three extra denominator units give six extra tile columns. The finite factor $(51{,}641/2{,}897)^{1/3}$ is about $2.61225$. Along this sequence of matched pairs, \eqref{eq:widen-general} gives the limit $K=Q_{13}^2/Q_{194}\approx2.60997$.}{Two square-tile graphs drawn at the same scale. The graph for three tenths spans nineteen columns and has 51,641 perfect matchings. The one for three sevenths spans thirteen columns and has 2,897 perfect matchings.}{fig:widening}

\textbf{The deduction.} Suppose the two fixed sites had the same Markov value $M$. Substitution of $M'=M$ in \eqref{eq:widen-general} would give $(q'p-qp')\ln K=(p-p')\ln Q_M$. For $p\ne p'$ this is the identity
\begin{equation}
 \boxed{\displaystyle\frac{q'p-qp'}{p-p'}=\frac{\ln Q_M}{\ln K}} .
 \label{eq:widen-deduction}
\end{equation}
If $p=p'$, the undivided relation gives $K=1$ under the same assumption. To see exactly what the deduction contributes, subtract $(p-p')\ln Q_M$ from $(q'p-qp')\ln K$ in \eqref{eq:widen-general}. The remainder is $p(\ln Q_{M'}-\ln Q_M)$. Since $p>0$, the equality is another way to state a collision when $K$ comes from those two growth rates. This observation motivated the search for an independent bound on the height difference. The verifier obtains that bound directly at the fixed sites. It bounds $F(p,q)=\ln Q_M$ throughout each cell, then uses integer lattice calculations to exclude equal heights between distinct sites. This lets one computation cover every pair in two cells, including sites whose arms have no matched numerator.

\setcounter{equation}{\value{wideningbase}}
\endgroup